\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,tikz,fancyhdr}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{172F43}
\definecolor{accent}{HTML}{00625F}
\definecolor{tint}{HTML}{DAECEA}
\definecolor{mute}{HTML}{4D606B}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={A greedy bound for the Turan densities of 3-uniform cliques},
  pdfauthor={Robert Hancock, Bernard Lidicky, Jan Volec},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{certificate}[theorem]{Certificate}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\av}[2]{\left[\!\left[ #1\right]\!\right]_{#2}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\renewcommand{\subsectionmark}[1]{}
\makeatletter
\long\def\@makecaption#1#2{%
  \vskip 6pt%
  {\small\noindent\textbf{#1.}\enspace #2\par}%
  \vskip 5pt}
\makeatother
\newcommand{\clq}{K_{k+1}^{(3)}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\huge\bfseries\color{ink} A greedy bound for the Tur\'an densities\\[4pt]
of 3-uniform cliques\par}
\vspace{14pt}
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large
Robert Hancock\footnote{School of Computing and Mathematical Sciences,
Birkbeck, University of London, Malet St, London WC1E 7HX, UK.
E-mail: {\tt r.hancock@bbk.ac.uk}.}
\qquad
Bernard Lidick\'{y}\footnote{Department of Mathematics, Iowa State
University, Ames, IA. E-mail: {\tt lidicky@iastate.edu}. Research of
this author is supported in part by NSF FRG DMS-2152490 and
DMS-2554129, the Simons Foundation TSM-00013439 and Scott Hanna
Professorship.}
\qquad
Jan Volec\footnote{Department of Theoretical Computer Science, Faculty
of Information Technology, Czech Technical University in Prague,
Th\'akurova 9, Prague, 160 00, Czech Republic. E-mail:
{\tt jan@ucw.cz}. Research of this author was supported by the grant
23-06815M of the Grant Agency of the Czech Republic.}
\par}
\end{center}
\setcounter{footnote}{0}
\renewcommand{\thefootnote}{\arabic{footnote}}
\begin{abstract}
We prove that for every $k\ge3$ the Tur\'an density of the complete
$3$-graph on $k+1$ vertices satisfies
$\pi(K_{k+1}^{(3)})\le1-3.5142/k^2$. More precisely, an $n$-vertex
$3$-graph in which every $k+1$ vertices span an edge has density at
least $3.5142/k^2$ once $n\ge 283808k$. This improves the constant
$2$ in de Caen's bound from 1983, which had been the best known for
large $k$. The constant $4$ predicted by Tur\'an's conjecture is
now known to be false (even asymptotically in $k$) by a recent
construction of Ma and Zhao. In the complementary setting,
every $n$-vertex $3$-graph with average degree $d>0$ has an
independent set of size at least $1.3255\,n/\sqrt d-1.3603\,n/d$.

The proof bounds the expected length of a weighted random greedy
independent set process. Its key observation is that when a pair of
vertices first becomes forbidden, the pair and the enlarged
independent set determine which vertex was just selected. Comparing
the probabilities of the two independent sets yields, at every time,
an inequality between rooted pattern counts. We combine these
inequalities with a time-dependent potential built from patterns on
at most five vertices. This leads to a semidefinite program on
patterns with at most six vertices, for which we give a certificate
checked in exact arithmetic.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Tur\'an's problem for complete \texorpdfstring{$3$}{3}-graphs}

A $3$-graph is a family of triples on a vertex set. Write $K_s^{(3)}$
for the complete $3$-graph on $s$ vertices and $\ex\left(n,K_s^{(3)}\right)$ for
the maximum number of edges in an $n$-vertex $3$-graph containing no
copy of $K_s^{(3)}$.
A moment of thought reveals that for every fixed $s$, the values of $\ex\left(n,K_s^{(3)}\right)$ are non-increasing,
and we define the \emph{Tur\'an density of $K_s^{(3)}$}, which we denote $\pi\left(K_s^{(3)}\right)$, as follows:
\[
 \pi\left(K_s^{(3)}\right)=\lim_{n\to\infty}
       \frac{\ex\left(n,K_s^{(3)}\right)}{\binom n3}.
\]

Determining the exact value of $\pi\left(K_s^{(3)}\right)$ for a single value $s\ge4$ is considered 
to be one of the most challenging open problems in extremal combinatorics dating back to a seminal work of Turán~\cite{Turan41},
who answered the analogous question for graphs.
Similarly, no Turán density of a non-trivial complete $\ell$-graph when $\ell\ge4$ has been known until very recently,
when it has been announced that $\pi\left(K_5^{(4)}\right) = 11/16$~\cite{Wang}.
For more information on Hypergraph Turán Problems, we refer the reader to a comprehensive survey by~Keevash\cite{Keevash}.

Write $\alpha(F)$ for the largest size of an independent set, a set
containing no edge of $F$. A $3$-graph is $\clq$-free precisely when
its missing triples form a $3$-graph $F$ with $\alpha(F)\le k$.
Such an $F$ meets every $(k+1)$-set and is called a Tur\'an
$(n,k+1,3)$-system~\cite{LiuPikhurko,Sidorenko95}. Its minimum
density tends to the \emph{missing density} $\tau_k:=1-\pi(\clq)$.

\para{Constructions}
The classical upper bound $\tau_k\le4/k^2$ comes from a simple
cyclic construction. Partition the vertices into $k$ nearly equal
parts $A_1,\ldots,A_k$, with indices modulo $k$, and let $F$ consist
of all triples inside a part together with all triples having two
vertices in $A_i$ and one in $A_{i+1}$. An independent set meets each
part in at most two vertices, and every part it meets twice is
followed by a part it misses, so it has at most $k$ vertices. The
two types of triples contribute $1/k^2$ and $3/k^2$ to the limiting
density. This is the $3$-uniform case of Sidorenko's
construction~\cite{Sidorenko81}; see~\cite[Section~9]{Keevash}. For
even $k$, taking all triples inside each of $k/2$ nearly equal parts
gives the same density.

Tur\'an~\cite{Turan61} conjectured that these constructions are optimal, that is,
$\tau_k=4/k^2$ for all $k\ge3$~\cite{Sidorenko95}. For $k=3$, where
the cyclic example is Tur\'an's original one, the conjecture is still
open, and, if true, then it is known to possess many extremal configurations:
Brown~\cite{Brown} gave further examples,
Kostochka~\cite{Kostochka} and Frohmader~\cite{Frohmader} constructed
exponentially many non-isomorphic ones, and
Fon-Der-Flaass~\cite{FonDerFlaass} gave a directed-graph construction
that includes Kostochka's. For $k\ge4$, Ma and
Zhao~\cite[Theorem~1.1]{MaZhao} recently disproved the conjecture by
showing $\tau_k<4/k^2$. As we explain in Section~\ref{sec:method},
their result implies that even $\lim_{k\to\infty}k^2\tau_k$ is
strictly smaller than~$4$.

\para{Upper bounds on the clique density}
De Caen~\cite{deCaen} used an inequality between counts of cliques
of consecutive orders to prove, for $n\ge k+1$,
\begin{equation}\label{eq:decaen}
 \frac{|F|}{\binom n3}\ge
 \frac{n-k}{n-2}\frac{1}{\binom k2}
 \qquad\text{if }\alpha(F)\le k .
\end{equation}
In particular $\tau_k\ge 2/(k(k-1))$. This is the case $r=3$ of his
bound $1-\pi(K_{k+1}^{(r)})\ge1/\binom{k}{r-1}$ for complete
$r$-uniform hypergraphs; see~\cite[Section~9]{Keevash} and the more
recent accounts~\cite{Bodnar,LiuPikhurko}. For triples we know of no
earlier improvement of the resulting asymptotic bound
$\liminf_{k\to\infty}k^2\tau_k\ge2$. Independently of our work,
Woo~\cite{Woo} recently improved de Caen's leading constant for every
fixed uniformity $r\ge3$ by a Poisson insertion argument. For triples
his bound gives $\liminf_{k\to\infty}k^2\tau_k\ge
25000/11969>2.0887$, and for $r\ge4$ the improvement is by a factor
$1/(1-\eps_r)$ with $\eps_r=(4r)^{-6(r-1)}/(8(r-1)!)$.
(The improvements of Chung and
Lu~\cite{ChungLu} and Lu and Zhao~\cite{LuZhao} concern the other
natural regime, $k=r$ with growing uniformity $r$.)

For individual small cliques, flag algebras~\cite{Razborov} give
much stronger bounds. For the tetrahedron, Chung and Lu~\cite{ChungLu}
proved $\pi(K_4^{(3)})\le(3+\sqrt{17})/12\approx0.5936$,
Razborov~\cite{Razborov4} reported a numerical flag algebra bound of
$0.561666$, and Jeong et al.~\cite{JeongEtAl} proved
$\pi(K_4^{(3)})<0.557789$. For $K_5^{(3)}$, Baber~\cite[Theorem~2.4.2]{Baber}
obtained $0.76954$. The flag algebra bounds of Lidick\'y and
Volec~\cite{LidickyVolec} for $K_4^{(3)},\ldots,K_7^{(3)}$ are listed in Table~\ref{tab:smallk}.
A further improvement $K_4^{(3)} < 0.55733$ was established by~Fujisawa, Kiem, Pokutta and Spiegel~\cite{FKPS}.
All these computations do not extend to large values of $k$; indeed, the forbidden clique
has $k+1$ vertices, so it yields a non-trivial constraint only if the considered flags have at least $k+1$
vertices.
However, the size of the semidefinite program grows rapidly with the order of the considered flags.

\subsection{The result}

\begin{theorem}\label{thm:main}
For every integer $k\ge3$,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \pi(\clq)\le 1-\frac{9765625}{2778889\,k^2}
             < 1-\frac{3.5142}{k^2}.}
\end{equation}
More precisely, with $a=1.935$ and $\rho=0.53344$, for every $n\ge3$,
\begin{equation}\label{eq:finite}
 \frac{\ex(n,\clq)}{\binom n3}
 \le 1-\frac{1}{\rho^2k^2}+\frac{3a}{2\rho kn}.
\end{equation}
In particular, the left side of \eqref{eq:finite} is at most
$1-3.5142/k^2$ whenever $n\ge 283808k$.
\end{theorem}

Combining \eqref{eq:main} with the cyclic construction gives
\[
  3.5142<\rho^{-2}\le k^2\tau_k\le4 ,
\]
so for every $k\ge3$ the missing density is now determined up to a
factor $4\rho^2<1.14$. Theorem~\ref{thm:main} improves on de Caen's
bound for every $k\ge3$ (Table~\ref{tab:smallk}). For
$3\le k\le6$ the flag algebra bounds of~\cite{LidickyVolec} are
stronger. For $k\ge7$, that is, from $K_8^{(3)}$ on, we know of no
better upper bound than~\eqref{eq:main}.

\begin{table}[ht]
\centering
\caption{Bounds on $\pi(\clq)$. Columns 3 and 4 round up. Column 5
quotes~\cite[Table~2]{LidickyVolec}, with dashes for cases omitted
there. Column 6 gives the lower bound from the classical construction.}
\label{tab:smallk}
\small
\begin{tabular}{rcrrrr}
\toprule
$k$ & Clique & de Caen & Theorem~\ref{thm:main} & Flag algebras & $1-4/k^2$\\
\midrule
3 & $K_4^{(3)}$ & 0.66667 & 0.60954 & 0.557522 & $5/9$\\
4 & $K_5^{(3)}$ & 0.83334 & 0.78037 & 0.757017 & $3/4$\\
5 & $K_6^{(3)}$ & 0.90000 & 0.85944 & 0.849270 & $21/25$\\
6 & $K_7^{(3)}$ & 0.93334 & 0.90239 & 0.897843 & $8/9$\\
7 & $K_8^{(3)}$ & 0.95239 & 0.92829 & -- & $45/49$\\
8 & $K_9^{(3)}$ & 0.96429 & 0.94510 & -- & $15/16$\\
10 & $K_{11}^{(3)}$ & 0.97778 & 0.96486 & -- & $24/25$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent sets in \texorpdfstring{$3$}{3}-graphs}

The proof of Theorem~\ref{thm:main} uses the hypothesis only through
$\alpha(F)\le k$, and its main step (Proposition~\ref{prop:weighted}
below) is a lower bound on the independence number of an arbitrary
$3$-graph. With equal weights it gives the following.

\begin{corollary}\label{cor:indep}
Let $F$ be a $3$-graph on $n$ vertices with average degree
$d=3|F|/n>0$. With $a,\rho$ as in Theorem~\ref{thm:main},
\[
 \alpha(F)\ \ge\ \frac{n}{\rho\sqrt{2d}}-\frac{3a\,n}{8\rho\, d}
          \ >\ 1.3255\,\frac{n}{\sqrt d}-1.3603\,\frac nd .
\]
\end{corollary}

\begin{proof}
Give every vertex weight $s/n$ with $s=n/\sqrt{2d}$ and put
$p=6|F|/n^3=2d/n^2$, so that $ps^2=1$. The triple integral
in~\eqref{eq:phi} equals $6|F|(s/n)^3=ps^3$. Hence
\[
 \Phi_F(w)=s-\frac{as^2}{2n}-\frac{ps^3}{3}
          =\frac{2n}{3\sqrt{2d}}-\frac{an}{4d}.
\]
Proposition~\ref{prop:weighted} gives $\Phi_F(w)\le\frac{2\rho}{3}\alpha(F)$.
Finally $1/(\rho\sqrt2)=3125/(1667\sqrt2)>1.3255$ and $3a/(8\rho)<1.3603$.
\end{proof}

For ordinary graphs, Tur\'an's bound $\alpha(G)\ge n/(d+1)$ is
sharp for disjoint cliques of equal order. For triples the natural
scale is $n/\sqrt d$. Call a constant $c\ge0$ \emph{admissible} if
\[
 \alpha(F)\ge(c-o(1))\,n/\sqrt d\qquad(d\to\infty)
\]
uniformly over all $3$-graphs $F$. An admissible $c$ gives
$\tau_k\ge2c^2/k^2$ for \emph{each fixed} $k\ge3$: apply it to
minimum Tur\'an $(n,k+1,3)$-systems as $n\to\infty$, for which
$2d/n^2\to\tau_k>0$ by~\eqref{eq:decaen}, so that $d\to\infty$ and
$k\ge c\sqrt{2/\tau_k}$. Conversely, upper bounds on $\tau_k$
restrict $c$. Disjoint copies of $K_m^{(3)}$, which have
$\alpha=2n/m$ and $d=\binom{m-1}2$, give $c\le\sqrt2$, and the
case $k=4$ of the result of Ma and Zhao~\cite{MaZhao} improves this
to $c\le\sqrt{8\tau_4}<\sqrt2$.

Table~\ref{tab:indep} collects the admissible constants we know of.
Spencer's deletion argument~\cite{Spencer} gives $c=2/3$: for $d\ge1$,
keep each vertex independently with probability $1/\sqrt d$ and
delete one vertex from each surviving edge, leaving at least
$n/\sqrt d-|F|/d^{3/2}=2n/(3\sqrt d)$ vertices in expectation. The
degree bound of Caro and Tuza~\cite{CaroTuza} (see also the
extension in~\cite{Thiele}) gives
\[
 \alpha(F)\ge\sum_v f(\deg_F v),\qquad
 f(z)=\int_0^1(1-t^2)^z\dd t
     =\frac{\Gamma(3/2)\Gamma(z+1)}{\Gamma(z+3/2)} .
\]
For integer $z$, $f(z)=1/\binom{z+1/2}{z}$. The integral
representation shows that $f$ is convex on $[0,\infty)$, so by
Jensen's inequality $\alpha(F)\ge n f(d)$ even for irregular $F$, and
Stirling's formula gives $f(d)\sim\sqrt\pi/(2\sqrt d)$; thus
$c=\sqrt\pi/2$ is admissible. Finally, de Caen's
bound~\eqref{eq:decaen} with $k=\alpha(F)$ (immediate for $k=2$)
gives $dk(k-1)\ge(n-k)(n-1)$, which shows that $c=1$ is admissible:
along any sequence with $d\to\infty$ and $k\sqrt d/n$ bounded we
have $k/n\to0$, so $(k\sqrt d/n)^2\ge1-o(1)$.
In the same way, the triple case of Woo's bound~\cite{Woo} gives
$c=\sqrt{12500/11969}$. Corollary~\ref{cor:indep} gives $c=1/(\rho\sqrt2)$.

\begin{table}[ht]
\centering
\caption{Admissible constants $c$ in $\alpha(F)\ge(c-o(1))\,n/\sqrt d$
and the corresponding lower bounds $2c^2$ on $k^2\tau_k$. Decimals
are rounded to four places.}
\label{tab:indep}
\small
\begin{tabular}{lcrcr}
\toprule
 & \multicolumn{2}{c}{$c$} & \multicolumn{2}{c}{$2c^2$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
 & Exact & Approx. & Exact & Approx.\\
\midrule
Spencer~\cite{Spencer} & $2/3$ & $0.6667$ & $8/9$ & $0.8889$\\
Caro--Tuza~\cite{CaroTuza} & $\sqrt\pi/2$ & $0.8862$ & $\pi/2$ & $1.5708$\\
de Caen~\cite{deCaen} & $1$ & $1.0000$ & $2$ & $2.0000$\\
Woo~\cite{Woo} & $\sqrt{12500/11969}$ & $1.0219$ & $25000/11969$ & $2.0887$\\
Corollary~\ref{cor:indep} & $1/(\rho\sqrt2)$ & $1.3256$ & $\rho^{-2}$ & $3.5142$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The method}\label{sec:method}

We build an independent set by a weighted random greedy process.
Random greedy processes are usually analysed by proving
concentration around the solution of a system of differential
equations~\cite{Wormald}, as for the $H$-free
process~\cite{BohmanKeevash} and for the random greedy independent
set algorithm in hypergraphs satisfying degree and codegree
conditions~\cite{BennettBohman}. Since our $F$ is arbitrary, no such
trajectory is available. Instead we bound the expected number of
selections directly, using exact inequalities that hold in
expectation at every time.

\para{Weights}
We first maximize the cubic polynomial $\Phi_F$ in~\eqref{eq:phi}
over all nonnegative vertex weights $w_x$. On the positive support,
the first-order conditions normalize the weighted degrees, and the
second-order conditions bound every weighted codegree
(Section~\ref{sec:weights}).

\para{The process and the potential}
An unselected vertex is active if it can be added to the independent
set. Each active vertex $x$ is selected at rate $w_x$. We record
\emph{blocked} pairs, whose two vertices can no longer both be
selected, and \emph{live} triples, edges of $F$ on active vertices
with no blocked pair. The active mass $M$ is the sum of the active
weights, hence also the total selection rate.

Our potential $B(t,S)$ is a time-dependent linear combination of
counts of patterns in these two relations. It starts at value at
least $\frac32\Phi_F(w)$ and vanishes when the process stops. If
its expected drift were at least $-\rho\,\E M$, integrating over
time would give at least $3\Phi_F(w)/(2\rho)$ selections in
expectation, because $\E M$ integrates to the expected number of
selections. We actually obtain drift at least $-\beta\,\E M$ with
$\beta$ slightly below $\rho$, up to small errors involving moments
of the blocked degrees; a correction term absorbs these errors
(Section~\ref{sec:drift}).

\para{Keeping track of pairs}
The second ingredient controls the blocked pairs, which accumulate
over time and which the drift alone cannot account for. Suppose that
selecting $v$ blocks the pair $xy$ for the first time. Then $v$ is
the unique vertex of the enlarged independent set forming an edge of
$F$ with $x$ and $y$. So the new independent set and the pair $xy$
determine the state before the selection, and we can compare the
probabilities of the two states without counting any pair twice.
The resulting insertion inequality (Lemma~\ref{lem:insertion})
bounds the expected weighted number of blocked pairs at time $t$
from below by $t$ times their expected weighted creation rate. The
weight given to a new pair may depend on its entire neighbourhood
\emph{after} the selection, which is what makes the inequality
useful in combination with the potential.

\para{Flags}
The drift of a pattern count is expressed by adding one position
for the selected vertex. Thus a potential on at most five positions
requires expansions on at most six, independently of $k$. We adapt
flag algebra products~\cite{Razborov} to unnormalized integrals
with replacement. Combining squares, local constraints and the
insertion inequalities, with a quadratic Bernstein basis for the
time variable, leads to a semidefinite program
(Sections~\ref{sec:flags}--\ref{sec:assembly}).
Section~\ref{sec:check} describes the exact checks required for
Certificate~\ref{cert:main}; they are carried out in a Lean
formalization of the whole proof (Appendix~\ref{sec:data}).

\para{Organization}
Section~\ref{sec:weights} chooses the vertex weights and deduces
Theorem~\ref{thm:main} from Proposition~\ref{prop:weighted}.
Section~\ref{sec:process} defines the process and proves the
insertion lemma, and Section~\ref{sec:drift} reduces
Proposition~\ref{prop:weighted} to a drift inequality with a small
error allowance. Sections~\ref{sec:flags} and~\ref{sec:cone} set up
the weighted flags and the inequalities between them, and
Section~\ref{sec:assembly} states the finite certificate and derives
Proposition~\ref{prop:weighted} from it. Section~\ref{sec:check}
and Appendix~\ref{sec:data} explain how the certificate is checked.
Appendix~\ref{sec:limits} contains the calculation behind the
following discussion of limits. Unless indicated otherwise,
terminating decimals denote exact rationals.

\para{Limits}
Ma and Zhao's result for $K_5^{(3)}$ alone already shows that
$\lim k^2\tau_k<4$. To see this, fix $j\ge3$ and, for $k\ge j$, put
$q=\lfloor k/j\rfloor$ and partition the vertices into $q$ nearly
equal parts. In each part take a minimum system with independence
number at most $j$. Their disjoint union has independence number
at most $qj\le k$, so letting $n\to\infty$ gives
$\tau_k\le q(1/q)^3\tau_j$. Thus $\limsup_{k\to\infty}k^2\tau_k
\le j^2\tau_j$ for every $j$, and hence
\[
 3.5142<\rho^{-2}\le\lim_{k\to\infty} k^2\tau_k
 =\inf_{j\ge3}j^2\tau_j\le16\tau_4<4 .
\]

Our method has its own limits. Any version of
Proposition~\ref{prop:weighted} valid with fixed $a,\rho>0$ gives
$\rho^{-2}\le16\tau_4$ by the same uniform-weight argument as in
Section~\ref{sec:weights}. Thus Ma and Zhao's construction forces
$\rho\ge1/(4\sqrt{\tau_4})>1/2$, independently of $a$. Complete
$3$-graphs give a separate, explicit restriction depending on $a$.
For $a=1.935$ the example $K_{26}^{(3)}$ forces
$\rho>0.50048877434$. For every fixed $0<a<2$ some complete
$3$-graph forces $\rho>1/2$, and as $a\uparrow2$ the strongest
lower bound from this family is
$\tfrac12+\tfrac9{80}(2-a)^2+O((2-a)^3)$
(Appendix~\ref{sec:limits}). Thus no choice of $a$ brings $\rho$
down to $1/2$, and for fixed $a$ the complete $3$-graphs already
show how much room is left above $1/2$.

\section{Choosing the vertex weights}\label{sec:weights}

Fix $a=1.935$ and $\rho=0.53344$ as in Theorem~\ref{thm:main}.
Let $F$ be any finite $3$-graph. Write $F_{xyz}$ for its symmetric
indicator, extended by zero on triples with a repeated entry. Assign
weights $w_x\ge0$ to its vertices. We use unnormalized integration,
so that $\int f(x)\dd x=\sum_x w_x f(x)$. Different positions are
always integrated independently, including when two positions take
the same value. Put $M=\sum_x w_x$ and
\begin{equation}\label{eq:phi}
 \Phi_F(w)=M-\frac a2\sum_x w_x^2
             -\frac13\int F_{xyz}\dd x\dd y\dd z .
\end{equation}
In particular, each unordered triple contributes six times to the integral.
The quadratic term will give a uniform bound on weighted codegrees.

\begin{proposition}\label{prop:weighted}
For every $F$ and every nonnegative weight vector $w$,
\[
                   \Phi_F(w)\le \frac{2\rho}{3}\,\alpha(F).
\]
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
Take $F$ to be the complement of a $\clq$-free $3$-graph on $n$ vertices,
so $\alpha(F)\le k$. Put $p=6|F|/n^3$ and take all weights equal to
$s/n$. Proposition~\ref{prop:weighted} gives
\[
 s-\frac{as^2}{2n}-\frac{ps^3}{3}\le\frac{2\rho k}{3}.
\]
The derivative of $3/s^2-2\rho k/s^3$ is $6(\rho k-s)/s^4$, so
$s=\rho k$ maximizes the limiting lower bound on $p$. At this value
\[
 \frac{|F|}{\binom n3}\ge p\ge\frac{1}{\rho^2k^2}-\frac{3a}{2\rho kn}.
\]
This proves \eqref{eq:finite}. Since $\rho=1667/3125$, its reciprocal
square is $9765625/2778889$. Finally,
\[
 \frac{3a/(2\rho)}{\rho^{-2}-3.5142}
   =\frac{151202109375}{532762}<283808,
\]
which proves the finite assertion as well.
\end{proof}

\para{The initial identities}
Fix $F$ and maximize \eqref{eq:phi} over $w\ge0$. If $F$ has no vertices, the claim is trivial. Otherwise write $n=|V(F)|$. A maximum exists since
$\Phi_F(w)\le M-aM^2/(2n)$, and putting a small weight on just one vertex
gives a positive value. Restrict $F$ to the positive support of a
maximizer. This preserves its value and can only decrease $\alpha(F)$.
All subsequent selections are made from this support. Write $M_0$ for
its mass and set
\[
 D_x^0=\int F_{xyz}\dd y\dd z,\qquad Q^0_{xy}=\int F_{xyz}\dd z.
\]
We are at an interior maximum on the support. Differentiating the
triple integral with respect to $w_x$ gives $3D_x^0$, and
$\partial D_x^0/\partial w_y=2Q^0_{xy}$. The first derivative and the
negative Hessian of $\Phi_F$ therefore give
\begin{equation}\label{eq:stationary}
 aw_x+D_x^0=1,\qquad
 \bigl(a\one_{\{x=y\}}+2Q^0_{xy}\bigr)_{x,y}\succeq0 .
\end{equation}
The quadratic form at $e_x-e_y$ for $x\ne y$ is $2a-4Q^0_{xy}$.
In particular,
\begin{equation}\label{eq:bounds}
 w_x\le 1/a,\qquad D_x^0\le 1,\qquad Q^0_{xy}\le a/2<1 .
\end{equation}
Multiplying the first identity in \eqref{eq:stationary} by $w_x$ and
summing over $x$ eliminates the triple integral from \eqref{eq:phi}.
Thus the quantity to be bounded is
\begin{equation}\label{eq:target}
 T:=\frac32\Phi_F(w)=M_0-\frac a4\sum_x w_x^2
             \ \ge\ \frac34 M_0 .
\end{equation}
We will construct a random independent set of expected size at least
$T/\rho$.

\section{Greedy selection and a marked pair}\label{sec:process}

We now define the greedy process, the state it carries, and the
insertion inequality that controls blocked pairs.
For an independent set $I$ in $F$, write
\[
 X_I=\{x\notin I:I\cup\{x\}\text{ is independent}\}.
\]
The \emph{state} $S(I)$ consists of the active vertices $X_I$, their
weights, and two symmetric relations. On these vertices set
\begin{align*}
 G_{xy}&=\one\{x=y\ \text{or}\ F_{vxy}=1\text{ for some }v\in I\},\\
 H_{xyz}&=F_{xyz}(1-G_{xy})(1-G_{xz})(1-G_{yz}).
\end{align*}
We call the pairs in $G$ \emph{blocked} and the triples in $H$ \emph{live}.
A blocked pair already prevents a triple containing it from being
selected in full. We include loops in $G$ so that a selection blocks
itself. At the initial state $S_0=S(\varnothing)$, $G$ consists of the
loops and $H=F$.

Within a state all integrals are over its active vertices. Use the notation
\[
 M=\int 1\dd x,\qquad d_x=\int G_{xy}\dd y,\qquad
 Q_{xy}=\int H_{xyz}\dd z,\qquad D_x=\int Q_{xy}\dd y .
\]
In particular $M_I:=M(S(I))$. The bounds $D_x\le1$ and $Q_{xy}\le a/2$
hold in every state by \eqref{eq:bounds}, because live triples are
only lost. Initially $d_x=w_x$, but $d_x$ can increase.

\para{One selection}
Let $v\in X_I$ and write $S_v=S(I\cup\{v\})$. A vertex $x$ is active
after selecting $v$ exactly when it was active before and $G_{vx}=0$.
On the survivors we have
\begin{equation}\label{eq:update}
 G'_{xy}=G_{xy}+H_{vxy},\qquad
 H'_{xyz}=H_{xyz}(1-H_{vxy})(1-H_{vxz})(1-H_{vyz}).
\end{equation}
Indeed, a previously unblocked pair of survivors becomes blocked just
when it completes a triple with $v$. All three pairs of that triple
were unblocked. The second identity removes precisely the triples
containing a newly blocked pair. These rules depend only on $S$ and $v$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
    vertex/.style={circle,fill=ink,inner sep=1.7pt},
    blocked/.style={draw=ink,line width=1.2pt},
    live/.style={fill=tint,draw=accent,line width=.8pt}]
  \coordinate (x) at (0,0);
  \coordinate (v) at (1.65,0);
  \coordinate (a) at (3.1,.78);
  \coordinate (b) at (3.1,-.78);
  \coordinate (c) at (4.55,0);
  \draw[live] (v)--(a)--(b)--cycle;
  \draw[live] (c)--(a)--(b)--cycle;
  \draw[blocked] (x)--(v);
  \foreach \u in {x,v,c} {\node[vertex,label=below:$\u$] at (\u) {};}
  \node[vertex,label=above:$y$] at (a) {};
  \node[vertex,label=below:$z$] at (b) {};
  \draw[->,ink,line width=.75pt] (5.55,0) -- node[above=3pt]{select $v$} (7.8,0);
  \draw[blocked] (9,.78)--(9,-.78);
  \node[vertex,label=above:$y$] at (9,.78) {};
  \node[vertex,label=below:$z$] at (9,-.78) {};
  \node[vertex,label=below:$c$] at (10.45,0) {};
\end{tikzpicture}
\caption{Solid segments are blocked pairs and shaded triangles are live
triples. Selecting $v$ removes $x$ and $v$, promotes $yz$ to a blocked
pair and makes $cyz$ redundant. Loops are suppressed.}
\label{fig:step}
\end{figure}

\subsection{The forward equations}

Start with $I=\varnothing$. In state $S(I)$ select each $v\in X_I$
at rate $w_v$. Equivalently, wait an exponential time of parameter $M_I$
and choose $v$ with probability $w_v/M_I$. Stop when $X_I$ is empty.
Let $I_t$ be the set selected by time $t$, $S_t=S(I_t)$, and $N$ the
final number of selections. We have $N\le\alpha(F)$.

Put $\mu_I(t)=\Pr(I_t=I)$ for every independent $I$. Then
\begin{equation}\label{eq:forward}
 \mu'_I+M_I\mu_I=\sum_{x\in I} w_x\mu_{I-x},
 \qquad \mu_I(0)=\one_{\{I=\varnothing\}},
\end{equation}
where $I-x=I\setminus\{x\}$ and $I+v=I\cup\{v\}$. To see this, in a time
interval of length $h$ the chance of two or more jumps is $O(h^2)$,
since all rates are bounded by $M_0$. Each $I-x$ can enter $I$ at
rate $w_x$, and the total rate out of $I$ is $M_I$.

For a function $B$ of the state put
\[
 (\cL B)(S)=\int \bigl(B(S_v)-B(S)\bigr)\dd v .
\]
For any $B(t,S)$ differentiable in $t$, multiplying \eqref{eq:forward}
by $B(t,S(I))$ and reindexing the incoming sum gives
\begin{equation}\label{eq:generator}
 \frac{\mathrm d}{\mathrm dt}\E B(t,S_t)
       =\E\bigl[(\partial_t+\cL)B(t,S_t)\bigr].
\end{equation}
The same calculation for $|I|$ gives
$\frac{\mathrm d}{\mathrm dt}\E|I_t|=\E M(S_t)$. In particular
\begin{equation}\label{eq:occupation}
             \int_0^\infty \E M(S_t)\dd t=\E N\le\alpha(F).
\end{equation}
There are finitely many jumps, and every nonterminal rate is at least
the least positive vertex weight. The absorption time therefore has
finite mean. In particular, if $B$ is uniformly bounded and vanishes
at terminal states, then $\E B(t,S_t)\to0$.

\subsection{Inserting one vertex}

Fix any nonnegative function $f(S;x,y)$ of a state and two ordered
active vertices. All additional vertices in a rooted flag can be
integrated out before applying the next lemma. Define
\begin{align}
 P_f(S)&=\int G_{xy} f(S;x,y)\dd x\dd y,\notag\\
 R_f(S)&=\int \left(\int_{X_{I+v}^2}
          H_{vxy} f(S_v;x,y)\dd x\dd y\right)\dd v,
             \qquad S=S(I).\label{eq:PR}
\end{align}
In $R_f$ the triple is tested \emph{before} selecting $v$ and $f$ is
evaluated \emph{afterwards}. The factor $H_{vxy}$ itself guarantees
that $x$ and $y$ survive.

\begin{lemma}[Insertion]\label{lem:insertion}
For every $t\ge0$,
\[
                     \E P_f(S_t)\ \ge\ t\,\E R_f(S_t).
\]
\end{lemma}
\begin{proof}
We first show that, whenever $v\in X_I$,
\begin{equation}\label{eq:insertset}
                     \mu_{I+v}(t)\ge t w_v\mu_I(t).
\end{equation}
Let $r_{I,v}$ be the left side minus the right side. Applying
\eqref{eq:forward} twice cancels the term $w_v\mu_I$ and gives
\[
 r'_{I,v}+M_{I+v}r_{I,v}
 =\sum_{x\in I}w_x r_{I-x,v}
    +t w_v(M_I-M_{I+v})\mu_I .
\]
Since $X_{I+v}\subseteq X_I$, the last term is nonnegative. Induction
on $|I|$ now proves \eqref{eq:insertset}. Indeed, $r_{I,v}(0)=0$, and
after multiplication by $e^{M_{I+v}t}$ the left side is the derivative
of $e^{M_{I+v}t}r_{I,v}$. For $I=\varnothing$ the sum is empty.

Expand $t\,\E R_f(S_t)$ over choices of $I,v,x,y$ and replace
$t w_v\mu_I$ by $\mu_{I+v}$ using \eqref{eq:insertset}. Group the terms
by $J=I+v$ and the ordered pair $(x,y)$. Each surviving term has
$G_{xy}=1$ in $S(J)$ and contributes
$\mu_J w_xw_y f(S(J);x,y)$. There is at most one such term. In fact,
$H_{vxy}=1$ in $S(I)$ implies
\[
                 \{z\in J:F_{zxy}=1\}=\{v\}.
\]
Thus $J,x,y$ determine $v$ and hence $I$. A loop never contributes.
The resulting sum is bounded above by $\E P_f(S_t)$.
\end{proof}

Taking $f=1$ gives $\E\int G_{xy}\dd x\dd y\ge
t\,\E\int H_{xyz}\dd x\dd y\dd z$. More generally, the lemma allows
the amount charged to a newly blocked pair to depend on its entire
neighbourhood in the new state.

\section{A drift criterion}\label{sec:drift}

Suppose we could find a bounded potential $B(t,S)$ which starts at
value at least $T$, vanishes at terminal states and satisfies
\[
           \E[(\partial_t+\cL)B(t,S_t)]\ge-\rho\,\E M(S_t).
\]
Integrating \eqref{eq:generator} and using \eqref{eq:occupation} would
give $T\le B(0,S_0)\le\rho\,\E N$, as required. The coefficient
calculation will give a slightly better constant in front of $M$, at
the price of small errors involving powers of $d_x$. This section
explains exactly how much error we can allow.

Put
\[
 \delta=10^{-9},\qquad \eps=\tfrac25\delta,\qquad
 \beta=0.53343961,\qquad U_i(S)=\int d_x^i\dd x\quad(i\ge0).
\]
Define the error allowance
\begin{equation}\label{eq:allowance}
 \begin{aligned}
 \mathcal E(S)
  &=\beta M+\eps\sum_{m=2}^6 (M+mU_{m-1})\\
  &=0.533439612\,M+\delta\int W(d_x)\dd x,\qquad
 W(z)=\tfrac25\sum_{m=2}^6 m z^{m-1}.
 \end{aligned}
\end{equation}
The terms $M+mU_{m-1}$ will bound the masses of connected patterns
on $m$ positions.

\begin{lemma}[Drift criterion]\label{lem:drift}
Suppose $B$ is bounded, continuously differentiable in time, vanishes
at terminal states, and $B(0,S_0)\ge T$. If, for all $t\ge0$,
\begin{equation}\label{eq:drift}
       \E[(\partial_t+\cL)B(t,S_t)]\ge-\E\mathcal E(S_t),
\end{equation}
then $T\le\rho\,\E N$.
\end{lemma}

\begin{proof}
We absorb all five moments with one correction. Put
\[
 C(z)=50+29z+14z^2+3z^3+3z^4,\qquad
 K(S)=\int C(d_x)\dd x .
\]
A fixed active vertex $x$ disappears at rate $d_x$. When it survives
the selection of $v$, its degree increases by at most $Q_{vx}$ by
\eqref{eq:update}. The function $C$ is increasing and convex on
$[0,\infty)$. As $0\le Q_{vx}\le1$, the gain for a surviving $x$ is
at most
\[
 C(d_x+Q_{vx})-C(d_x)
        \le Q_{vx}\bigl(C(d_x+1)-C(d_x)\bigr).
\]
This upper bound is nonnegative, so we may sum it over all $v$.
Using $\int Q_{vx}\dd v=D_x\le1$ and counting the losses separately,
we obtain
\begin{align}
 \cL K
 &\le \int\bigl(C(d_x+1)-C(d_x)-d_xC(d_x)\bigr)\dd x\notag\\
 &\le 49M-\int W(d_x)\dd x .\label{eq:correction}
\end{align}
Indeed, the polynomial in the first line is
\[
 C(z+1)-C(z)-zC(z)=49-z-2z^2-2z^3-3z^4-3z^5
                  \le 49-W(z)\qquad(z\ge0).
\]
This also explains the choice of $C$. The term $-zC(z)$ sets the
leading coefficient, and each successive coefficient of $C$ can be
chosen in descending order to dominate the corresponding term of $W$.

Take $\widetilde B=B-\delta K$. Subtracting $\delta$ times
\eqref{eq:correction} from \eqref{eq:drift} gives
\[
 \E[(\partial_t+\cL)\widetilde B(t,S_t)]
       \ge -0.533439661\,\E M(S_t).
\]
The new potential is bounded on this fixed finite system and vanishes
at absorption. Integrating as above gives
$\widetilde B(0,S_0)\le0.533439661\,\E N$. Initially $d_x=w_x<1$, so
\[
 K(S_0)\le C(1)M_0=99M_0\le132T
\]
by \eqref{eq:target}. Consequently
\[
 (1-132\delta)T\le0.533439661\,\E N
                 \le (1-132\delta)\rho\,\E N,
\]
which proves the lemma.
\end{proof}

\section{Weighted flags}\label{sec:flags}

We use the product and averaging operations of flag algebras
\cite{Razborov} with a finite weighted interpretation. The two
conventions that matter here are sampling with replacement and
retaining the order of each term. In particular, adjoining a free
position multiplies an integral by $M$, which varies with the state.

\subsection{Patterns, products and averaging}

A \emph{pattern} on $m$ positions $0,\ldots,m-1$ specifies the graph
of blocked pairs and the set of live triples, with no live triple
containing a blocked pair. The loops are implicit. The pattern
$S[\mathbf x]$ induced by $\mathbf x=(x_0,\ldots,x_{m-1})$ records
the values of both relations on the positions. Equal sampled vertices
give a blocked pair. A pattern is \emph{connected} if replacing each
triple by its three pairs produces a connected graph together with
the blocked pairs.

For a labelled pattern $L$ write
\[
 t_L(S)=\int\one\{S[\mathbf x]=L\}\dd\mathbf x .
\]
Write $[L]$ for its isomorphism class and $o_L=m!/|\Aut L|$ for the
number of distinct labellings. Since the product measure is invariant
under permutations, all labellings have the same integral. Thus
\begin{equation}\label{eq:labelling}
  m_{[L]}(S):=\int\one\{S[\mathbf x]\simeq L\}\dd\mathbf x
                =o_L\,t_L(S).
\end{equation}
In sums indexed by classes we choose a representative $L$ of each
class, once and for all.

A flag fixes the first $r$ positions, called the roots. For an ordered
root tuple $U$ and a pattern $L$ on $r+s$ positions its value is
\[
 [L]_r(S;U)=\int \one\{S[U,\mathbf y]\simeq_r L\}\dd\mathbf y ,
\]
where $\simeq_r$ fixes the roots pointwise. This sums over all
\emph{distinct} labellings of the $s$ free positions. The value vanishes
if $U$ induces the wrong root type. For a function $g$ of the roots use
the averaging notation
\[
                   \av{g}{U}(S)=\int g(S;U)\dd U .
\]
One may average just some of the roots and leave the others exposed.
For instance a function of three roots gives a test $f(S;x,y)$
in \eqref{eq:PR} by integrating out its third root. A nonnegative
function gives a nonnegative test.

To multiply flags, identify the roots and give each factor its own
free positions. This rule follows by multiplying the two finite sums.
The induced relations crossing the two sets of free positions are
unrestricted. For example, with one root $x$, the blocked-neighbour
flag has value $d_x$ and
\[
       \av{d_x^2}{x}=\int G_{xy}G_{xz}\dd x\dd y\dd z.
\]
This includes the contribution from $y=z$. No distinctness correction
is needed at any order.

\para{Two generator identities}
The previous product occurs naturally in a drift. Write
$g(S)=\int G_{xy}\dd x\dd y$ and $h(S)=\int H_{xyz}\dd x\dd y\dd z$.
A selection deletes mass $d_v$, so $\cL M=-g$. Moreover,
\begin{equation}\label{eq:graphdrift}
 \cL g=h-2\av{d_x^2}{x}
             +\int G_{xy}G_{xv}G_{yv}\dd x\dd y\dd v .
\end{equation}
Indeed, the gain consists of the pairs promoted by $v$. An old pair
$xy$ is lost if $G_{xv}=1$ or $G_{yv}=1$, giving the last two terms
by inclusion--exclusion. Already these first two drifts involve the
counts $g$ and $h$ compared by Lemma~\ref{lem:insertion}.

\subsection{A bound for one labelled pattern}

Since our integrals are unnormalized, the trivial bound $t_L\le M^m$
does not control the cost of a small negative coefficient uniformly
in the initial system. Connectedness gives a bound of precisely the
form needed in \eqref{eq:allowance}.

\begin{lemma}\label{lem:connected}
For a connected labelled pattern $L$ on $m\ge2$ positions,
\[
                      t_L(S)\le M+mU_{m-1}(S).
\]
\end{lemma}
\begin{proof}
Start at any one position. While some positions remain unreached,
choose a pair or triple of $L$ meeting both the reached and unreached
sets, and add all its new positions. Connectedness ensures that this
is possible. Bound the induced indicator from above by retaining
only the edges used in this procedure.

Suppose first that all sampled degrees are at most one. Keep this
restriction and sum out the new positions in reverse order of
addition. A pair at an old vertex $x$ costs at most $d_x$. A triple
adding two positions costs at most $D_x$, and one adding a single
position costs at most $Q_{xy}$ at its two old vertices. All three
costs are at most one, leaving at most $M$ for the first position.

For the remaining tuples sum over the $m$ possible choices of a
maximum-degree position, allowing ties to be counted several times.
Fix its value $x$, with $d_x>1$, and grow the pattern from this
position. Retain the restriction that all other degrees are at most
$d_x$. Every step now costs at most $d_x$ and there are at most $m-1$
steps. Integration in $x$ costs at most $U_{m-1}$ for each choice of
the first position.
\end{proof}

\section{The rooted inequalities}\label{sec:cone}

We collect the pointwise inequalities used in the certificate.
We will combine them with the insertion inequality by taking
expectations over the random state $S_t$.

\subsection{Squares and local constraints}

Let $g=g(S;U)$ be a real linear combination of flags on the same
ordered roots. We use
\begin{equation}\label{eq:basicpos}
 \av{g^2}{U},\qquad
 \av{(1-D_{x_i})g^2}{U},\qquad
 \av{(a/2-Q_{x_ix_j})g^2}{U}.
\end{equation}
Each integrand is nonnegative by \eqref{eq:bounds}. We can also use a
nonnegative multiple of a pattern indicator in place of $g^2$.
At $S_0$ there are three additional rules.
\begin{enumerate}
\item Use $1/a-d_{x_i}\ge0$ as a multiplier of a nonnegative indicator.
\item Add an arbitrary multiple of a pattern indicator times
$1-ad_{x_i}-D_{x_i}$. It vanishes by \eqref{eq:stationary}.
\item For a labelled pattern $L$ on $r$ roots and a vector
$z\in\mathbb R^r$, use
\begin{equation}\label{eq:hess}
 \av{\one\{S_0[U]=L\}
       \sum_{i,j=0}^{r-1} z_i z_j
           \bigl(aG_{x_ix_j}+2Q_{x_ix_j}\bigr)}{U}\ge0.
\end{equation}
Indeed, the sum is the quadratic form in \eqref{eq:stationary}
applied to the vector with coordinate $\sum_{i:x_i=x}z_i$ at $x$.
This argument includes coincident roots.
\end{enumerate}

\subsection{A square with two additional roots}

The following cancellation saves two positions in one term.
Fix $x$ in $U$ and let $h=h(S;U,y,z)$ be a flag combination with two
additional roots. We require $h=0$ unless $H_{xyz}=1$, by using only
flags whose root type contains this triple. Put
\begin{equation}\label{eq:special}
\begin{aligned}
 J_x(g,h)
   &:=(1-D_x)g^2+\int H_{xyz}(g+h)^2\dd y\dd z\\
   &=g^2+\int H_{xyz}\bigl(2gh+h^2\bigr)\dd y\dd z .
\end{aligned}
\end{equation}
The first line proves nonnegativity. In the second line the term
$D_xg^2$ has cancelled. Both copies of $h$ in $h^2$ share $y,z$,
whereas their free positions are integrated independently. We use
$\av{J_x(g,h)}{U}$ in two cases.
\begin{itemize}
\item With one root $U=(x)$, take at most two free positions for $g$
and at most one for $h$. The mixed product uses at most $3+2+1=6$
positions. Without the cancellation, $D_xg^2$ could use seven.
\item With three roots $U=(x_0,x_1,x_2)$ spanning just the blocked
pairs $01,02$, take $x=x_1$ and at most one free position for $g$.
Here $h$ is a linear combination of disjoint induced events on the
five positions $(U,y,z)$, each invariant under exchanging $y,z$ and
requiring $H_{xyz}=1$. Thus the square of $h$ has no off-diagonal
products between these events. The largest mixed product again uses
six positions.
\end{itemize}
The support condition on $h$ allows us to omit the factor $H_{xyz}$
from terms containing $h$ in the expansion.

\subsection{Interpolation of squares}

Write
\[
 b_0(u)=u^2,\qquad b_1(u)=2u(1-u),\qquad b_2(u)=(1-u)^2 .
\]
Let $\mathcal Q(v)$ be one of the quadratic expressions above,
using $v$ for its coefficient vector. For \eqref{eq:special} use the
concatenated vectors of $h$ and $g$. With $\mathcal Q(v,w)$ denoting
the associated symmetric bilinear form, expansion gives
\begin{equation}\label{eq:cross}
 \mathcal Q(uv_0+(1-u)v_2)
    =b_0 \mathcal Q(v_0)+b_1 \mathcal Q(v_0,v_2)+b_2 \mathcal Q(v_2).
\end{equation}
We form $(A_0,A_1,A_2)$ by adding nonnegative terms in single
coordinates and triples $(\mathcal Q(v_0),\mathcal Q(v_0,v_2),\mathcal Q(v_2))$. Thus
\begin{equation}\label{eq:Apositive}
               \sum_{j=0}^2 b_j(u)A_j(S)\ge0
               \qquad(0\le u\le1).
\end{equation}
The middle coefficient can have either sign. Only the interpolated sum is discarded.

\section{The six-position certificate}\label{sec:assembly}

\subsection{Why three coefficients suffice for the time variable}

Take $\lambda=6/5$ and $u=e^{-\lambda t}$. We use a potential of the form
\[
                 B(t,S)=\sum_{j=0}^2 b_j(u) B_j(S).
\]
The three weights are the probabilities that zero, one or two of two
independent exponential clocks of rate $\lambda$ have rung by time $t$.
Their derivatives are $-2\lambda b_0$, $2\lambda b_0-\lambda b_1$
and $\lambda b_1$. Put
\[
 \cT_0=\cL B_0+2\lambda(B_1-B_0),\qquad
 \cT_1=\cL B_1+\lambda(B_2-B_1),\qquad
 \cT_2=\cL B_2 .
\]
It follows directly that
\begin{equation}\label{eq:interpolate}
                 (\partial_t+\cL)B=\sum_{j=0}^2 b_j(u)\cT_j.
\end{equation}
In particular the time derivative stays in the same three-dimensional
space.

To use the insertion lemma in this space, let
$p(u)=\sum_j p_j b_j(u)$ and $q(u)=\sum_j q_j b_j(u)$ satisfy
\begin{equation}\label{eq:sign}
           p(u)\ge0,\qquad -p(u)\log u\ge\lambda q(u)
                         \qquad(0<u\le1).
\end{equation}
Then $t p(u)\ge q(u)$. For any nonnegative test $f$,
\begin{equation}\label{eq:weightedinsert}
              \E\bigl[p(u)P_f(S_t)-q(u)R_f(S_t)\bigr]\ge0
\end{equation}
by Lemma~\ref{lem:insertion} and $R_f\ge0$. There is no sign restriction
on $q$. As a simple example take $p=(1+u)/2$ and $q=(1-u)/\lambda$.
In this case the second condition follows from
$-\log u\ge2(1-u)/(1+u)$. The difference vanishes at $1$ and has
derivative $-(1-u)^2/(u(1+u)^2)$.

\subsection{The finite assertion}

Each $B_j$ is a linear combination of the $147$ connected classes on
one to five positions,
\[
                   B_j(S)=\sum_{[L]}\beta_{j,L}\,m_{[L]}(S).
\]
Through order three the classes are the singleton, the blocked
pair, the live triple, the path of two blocked pairs and the triangle
of three blocked pairs; all counts are induced. For orientation,
Table~\ref{tab:B} gives these low-order coefficients.

\begin{table}[ht]
\centering
\caption{Coefficients of the potentials through order three, rounded to
six decimal places. The exact values are in the file
\file{PotentialData.lean} of the Lean project.}
\label{tab:B}
\begin{tabular}{crrrrr}
\toprule
$j$ & Singleton & Blocked pair & Live triple & Path & Triangle\\
\midrule
0 & $1.361449$ & $-1.086823$ & $-0.226730$ & $0.259011$ & $0.331418$\\
1 & $1.342357$ & $-0.982912$ & $-0.227102$ & $0.226561$ & $0.203809$\\
2 & $1.314506$ & $-0.849198$ & $-0.206799$ & $0.173689$ & $0.057274$\\
\bottomrule
\end{tabular}
\end{table}

Take $A_{\rm in}$ from the initial inequalities in Section~\ref{sec:cone}
and $(A_0,A_1,A_2)$ as in \eqref{eq:Apositive}. Each of $21$ tests
$f_\ell$ is a sum of nonnegative multiples of labelled indicators and
flag squares on at most five positions, averaged except at $0,1$.
Thus $f_\ell\ge0$. Give each test time polynomials $p_\ell,q_\ell$.

The four expressions to be expanded are
\begin{align}
 Z_{\rm in}&=B_0-M+\tfrac a4\int G_{xy}\dd x\dd y-A_{\rm in},
                                                   \label{eq:initialres}\\
 Z_j&=\cT_j-A_j-\sum_{\ell=1}^{21}
             \bigl(p_{\ell j}P_{f_\ell}-q_{\ell j}R_{f_\ell}\bigr),
                  \qquad j=0,1,2.                  \label{eq:res}
\end{align}
For each order, group all labellings together and use the integrals
$t_L$ of \eqref{eq:labelling}, one labelled representative per class.
Thus the convention for the residuals is
\begin{equation}\label{eq:expand}
        Z_j(S)=\sum_{[L]}c_j(L)t_L(S),\qquad
        c_j(L)=\sum_{L'\simeq L}\gamma_j(L'),
\end{equation}
where $\gamma_j(L')$ is the coefficient of the particular ordered
pattern $L'$ before grouping. The sum is over distinct labellings.
We use the same convention for $c_{\rm in}$. In particular,
$\beta_{j,L}m_{[L]}$ contributes $o_L\beta_{j,L}$ to the coefficient
of $t_L$.

\begin{certificate}[Finite checks]\label{cert:main}
There exist coefficients in the format described in Appendix~\ref{sec:data}
satisfying the following conditions.
\begin{enumerate}
\item All $21$ pairs $p_\ell,q_\ell$ satisfy \eqref{eq:sign}.
\item The expansion of $Z_{\rm in}$ uses at most five positions.
One has $c_{\rm in}(L)\ge0$ whenever exchanging the endpoints of
each blocked pair preserves $L$.
\item The expansions of $Z_0,Z_1,Z_2$ use at most six positions.
For each $j$ the disconnected coefficients vanish, and
\begin{equation}\label{eq:budgets}
 c_j(\bullet)\ge-\beta,\qquad
 \sum_{\substack{[L]\\ |L|=m}}\max\{0,-c_j(L)\}\le\eps
                     \quad(2\le m\le6).
\end{equation}
Here $\bullet$ is the one-position pattern,
$\beta=0.53343961$ and $\eps=4\cdot10^{-10}$.
\end{enumerate}
\end{certificate}

Section~\ref{sec:check} explains how the certificate is checked, and
Appendix~\ref{sec:data} describes the Lean formalization that checks
it, together with an independent Python verifier.

\begin{proof}[Proof of Proposition~\ref{prop:weighted} from Certificate~\ref{cert:main}]
At $S_0$ any two positions joined by a blocked pair sample the same
vertex. Exchanging them preserves the pattern. Thus the second check
gives $Z_{\rm in}(S_0)\ge0$. Since $A_{\rm in}(S_0)\ge0$ and
$\int G_{xy}\dd x\dd y=\sum_x w_x^2$ there, we get
$B(0,S_0)=B_0(S_0)\ge T$. The $B_j$ are bounded on the finite state
space and have no constant terms, so vanish at terminal states.

The third check and Lemma~\ref{lem:connected} give in every state
\[
  Z_j(S)\ge -\beta M-\eps\sum_{m=2}^6(M+mU_{m-1})=-\mathcal E(S).
\]
The bound is on the \emph{sum} of the negative parts, with all
multiplicities included. Interpolating \eqref{eq:res} by \eqref{eq:interpolate} gives
\[
 (\partial_t+\cL)B
  =\sum_j b_j Z_j+\sum_j b_j A_j
      +\sum_{\ell=1}^{21}\bigl(p_\ell(u)P_{f_\ell}-q_\ell(u)R_{f_\ell}\bigr).
\]
The first sum is at least $-\mathcal E$, and the second is nonnegative
by \eqref{eq:Apositive}. At the random state $S_t$ the last sum has
nonnegative expectation by the first check and \eqref{eq:weightedinsert}.
This proves \eqref{eq:drift}. Lemma~\ref{lem:drift} gives
$\tfrac32\Phi_F(w)=T\le\rho\,\E N\le\rho\,\alpha(F)$.
Maximality of $\Phi_F(w)$ completes the proof.
\end{proof}

\section{Verification of the certificate}\label{sec:check}

We describe how to verify Certificate~\ref{cert:main} from the
coefficient file, including the reduction of the logarithmic
inequalities to rational arithmetic. First check the format and
sign restrictions in Appendix~\ref{sec:data}, the orders of all
expanded terms, and the root types and support conditions in
Section~\ref{sec:cone}.
The necessary files are available at \url{https://doi.org/10.5281/zenodo.25713416}.

\subsection{Time inequalities}

Each of the $21$ pairs $p_\ell,q_\ell$ must satisfy~\eqref{eq:sign}.
The first two tests can be checked by hand. Their $p$'s are
$u(1+u)/2$ and $(1-u)(1+u)/2$, that is, the pair following
\eqref{eq:weightedinsert} multiplied by $u$ and by $1-u$, which
gives two more admissible pairs. Comparing the three coefficients in
the $b_j$ basis, their $q$'s satisfy $q\le u(1-u)/\lambda$ and
$q\le(1-u)^2/\lambda$, respectively, and one may decrease any
coefficient of $q$ in the $b_j$ basis because each $b_j$ is
nonnegative. The following uniform check, which
reduces~\eqref{eq:sign} to finitely many rational inequalities,
handles all $21$ tests. On an interval
$[l,b]\subseteq[0,1]$ with $l<b$, change variables to
\[
 x=1-u/b,\qquad h=1-l/b,\qquad
 P(x)=p(b(1-x)),\qquad Q(x)=q(b(1-x)).
\]
Write $b=2^{-r}v$ with $r\ge0$ an integer and $1/2<v\le1$. Set
\[
 L(z)=2\sum_{i=0}^{19}\frac{z^{2i+1}}{2i+1},\qquad
 T_b(x)=rL(1/3)+L\!\left(\frac{1-v}{1+v}\right)
                     +\sum_{i=1}^8\frac{x^i}{i}.
\]
For $0\le z<1$, integrating
$2\sum_{i=0}^{19}z^{2i}\le 2/(1-z^2)$ from zero gives
$L(z)\le\log((1+z)/(1-z))$. Similarly, integrating
$\sum_{i=0}^7 x^i\le 1/(1-x)$ bounds the last sum by $-\log(1-x)$.
Consequently, for $u>0$ in the interval,
\[
 T_b(x)\le r\log 2-\log v-\log(1-x)=-\log u .
\]
It suffices to check that $P$ and $PT_b-\lambda Q$ are nonnegative
on $[0,h]$. These are polynomials of degrees at most two and ten.

For $s(x)=\sum_{j=0}^d s_jx^j$ we use the identity
\begin{equation}\label{eq:Bern}
 s(hy)=\sum_{i=0}^d
 \left(\sum_{j=0}^i s_j h^j\frac{\binom ij}{\binom dj}\right)
              \binom di y^i(1-y)^{d-i}.
\end{equation}
Indeed, multiply $y^j$ by $(y+(1-y))^{d-j}$ and use
$\binom{d-j}{i-j}=\binom di\binom ij/\binom dj$.
Thus it suffices that every parenthesized coefficient be nonnegative.

Start with $[0,1]$ and bisect an interval whenever either polynomial
fails this sufficient test. Recompute the logarithmic lower bound on
each child. On the interval containing zero only the polynomials are
evaluated at $x=1$. A finite cover by successful intervals for each
test certifies the first assertion of Certificate~\ref{cert:main}.
Across all $21$ tests the verifier uses $460$ intervals, and the
largest depth of bisection is $23$.

\subsection{Expansion by restriction}

The following rule handles all the flag products. Give each summand
its own ordered list of positions. For each complete pattern on this
list, restrict it to the positions appearing in each factor. Include
the coefficient of the summand exactly when all the restrictions
match. An induced flag requires a match up to permutation of its free
positions. A single edge factor requires only the presence of that
edge. For example, in
\[
 \av{(1-D_x)d_x^2}{x}
   =\int G_{xy}G_{xz}\dd x\dd y\dd z
      -\int G_{xy}G_{xz}H_{xvw}\dd x\dd y\dd z\dd v\dd w
\]
the two tests have orders three and five. On a triple of positions
the first accepts the path centred at $x$ and the triangle. In the
second, there is no restriction on relations crossing from $\{y,z\}$
to $\{v,w\}$ beyond consistency with the three required edges.
This rule is exact because completing the unspecified relations
partitions the tuples in the defining integral. In particular it
does not require a common order for the two terms.

\para{The initial inequality}
For each graph on $m$ positions enumerate every subset of triples
containing no graph edge. Discard a pattern if some transposition
of the ends of a graph edge fails to preserve it. Expand
\eqref{eq:initialres} by restriction and add coefficients within
classes. Table~\ref{tab:start} gives the counts. Every retained
class has a nonnegative coefficient.

\begin{table}[ht]
\centering
\caption{The initial check. The last row counts classes with
$c_{\rm in}(L)>0$; the other retained classes have coefficient zero.}
\label{tab:start}
\begin{tabular}{lrrrrr}
\toprule
Order & 1 & 2 & 3 & 4 & 5\\
\midrule
Retained labelled patterns & 1&2&6&36&1\,250\\
Retained classes & 1&2&4&10&49\\
Strictly positive & 1&1&2&5&37\\
\bottomrule
\end{tabular}
\end{table}

For example, put $s=10^{14}$, the scale used below. At order one
the inputs are the singleton coefficient of $B_0$, the
term $-M$, the constant part of a stationarity identity and the
constant entries of three one-root squares. These give
\[
\begin{aligned}
 s^2 c_{\rm in}(\bullet)
  &=s(136144936997932-s-32926211747921)\\
  &\quad -2419350099956^2-17516767311433^2-3030203467099^2\\
  &=36401220808774>0 .
\end{aligned}
\]
The positive margin is less than $1/s$ in the unscaled coefficient
$c_{\rm in}(\bullet)$. Rounding the singleton coefficient of $B_0$ to
six decimal places, as in Table~\ref{tab:B}, would make this
residual negative.

\subsection{The three drift inequalities}

For an order-$m$ pattern $L$, the grouped coefficient in
\eqref{eq:expand} can equivalently be computed as
\begin{equation}\label{eq:orbitsum}
          c_j(L)=\frac1{|\Aut L|}
             \sum_{\sigma\in\mathfrak S_m}\gamma_j(L^\sigma).
\end{equation}
Indeed, each distinct labelling occurs $|\Aut L|$ times. We enumerate
graphs up to isomorphism. For each graph we take one representative
of each orbit of allowed triple sets under the graph automorphisms.
This is exhaustive and irredundant, since any isomorphism first
identifies the graphs. The stabilizer of the triple set in this
action is exactly $\Aut L$.

\para{Terms involving a selection}
Two terms in \eqref{eq:res} require a state update. We describe their
contributions to the numerator in \eqref{eq:orbitsum}.
\begin{enumerate}
\item For $\cL B_j$, distinguish one position $v$ and let $L^-$ be
the pattern on the others. Subtract $\beta_{j,L^-}$, taking absent
coefficients to be zero. If $v$ has no blocked pair to the other
positions, form $L^+$ by \eqref{eq:update} and add $\beta_{j,L^+}$.
If there is a blocked pair, the tuple cannot survive and the new
contribution is zero. Multiply by $(m-1)!$ for the orders of the
remaining positions and sum over $v$.
\item For $R_f$ perform the same survival test and update. For each
newly blocked pair in $L^+$, put its endpoints in positions $0,1$
of the test in either order, and permute the remaining positions.
These are the $2(m-3)!$ orders for that pair. Evaluate the test by
restriction on $L^+$. This counts exactly the tuples in
\eqref{eq:PR}, including survival of every free position of the test.
\end{enumerate}
For $P_f$, evaluate the test in the original pattern at a blocked
pair. In both $P_f$ and $R_f$ one may first group the test terms
under permutations preserving the distinguished pair as a set.
Indeed the other positions are integrated freely and the pair is
summed in both orders. The signs in the residual are $-p_{\ell j}$
for $P_{f_\ell}$ and $+q_{\ell j}$ for $R_{f_\ell}$.

\para{An example at order three}
Consider the contribution of the blocked-pair term of $B_j$,
with coefficient $b$, to $\cL B_j$. On the live triple, each of
the three choices of $v$ creates the opposite pair. The numerator
in \eqref{eq:orbitsum} is $3\cdot2!\,b$, and division by $3!$
gives $b$. On the path, selecting either leaf destroys the opposite
blocked pair. Selecting the centre gives zero since the other two
positions were unblocked. The numerator is $-2\cdot2!\,b$ and the
automorphism group has order two, giving $-2b$. On the triangle
every choice loses one pair, giving $-b$. These are exactly the
three coefficients obtained by expanding \eqref{eq:graphdrift}.

\para{Totals}
All drift coefficients can be accumulated with common denominator
$4s^3$. The factor $s^3$ allows a time coefficient multiplying a
square, and the factor four allows both polarization and a codegree
multiplier. The initial calculation uses rational arithmetic throughout,
including division by $a$.

Write $e_{jm}=\sum_{[L]:\,|L|=m}\max\{0,-c_j(L)\}$.
\begin{table}[!htb]
\centering
\caption{Drift checks. For $m\ge2$, the three middle counts give the
numbers of negative coefficients at order $m$ for $j=0,1,2$. The last
column rounds the largest total deficit over the three coordinates
upwards.}
\label{tab:drift}
\small
\begin{tabular}{rrrrrrr@{\qquad}r}
\toprule
$m$ & Labelled & Classes & Connected & $j=0$ & $j=1$ & $j=2$
     & $\lceil10^{15}\max_j e_{jm}\rceil$\\
\midrule
1 & 1 & 1 & 1 & -- & -- & -- & $533\,439\,607\,607\,680$\\
2 & 2 & 2 & 1 & 1 & 1 & 1 & $27$\\
3 & 9 & 5 & 3 & 2 & 1 & 1 & $42$\\
4 & 113 & 19 & 13 & 8 & 6 & 9 & $886$\\
5 & 6\,212 & 151 & 129 & 81 & 61 & 57 & $35\,192$\\
6 & 3\,702\,013 & 7\,571 & 7\,400 & 440 & 554 & 539 & $337\,417$\\
\bottomrule
\end{tabular}
\end{table}

The calculation gives zero on every disconnected class. By
Table~\ref{tab:drift},
\[
 e_{j1}\le0.533439607607680<\beta
 \quad\text{and}\quad
 e_{jm}\le337417\cdot10^{-15}<\eps\quad(2\le m\le6).
\]
This proves
\eqref{eq:budgets} and completes the verification of
Certificate~\ref{cert:main}.

\section*{Acknowledgments}

We thank Alexander Clifton and Daniela \v{C}ern\'a for various fruitful
discussions on the topic; in particular, they co-developed the original flag algebra argument from which this work has bootstrapped.

\section*{Declaration of AI use}

The results of this paper were obtained with GPT-6.3 Astra. The
exposition was streamlined, and the writing was updated with Claude
Opus~5.5. 

\appendix
\section{Reading and reproducing the certificate}\label{sec:data}

The directory \file{certificate} contains the coefficient file
\file{proof.json}, a verifier and its output \file{verification.txt}.
Run \file{python3 verify.py} there with Python~3.10 or later and
assertions enabled. The verifier uses only the standard library and
checks the SHA-256 digest of \file{proof.json}. Semidefinite
optimization gave the coefficients; verification uses exact rational
arithmetic. Independently, a Lean formalization of the whole proof,
described at the end of this appendix, contains the same
coefficients as Lean source.

\subsection{Data conventions}

The field \file{scale} is $s=10^{14}$. Divide every stored scalar
coefficient, rate and vector entry by $s$. Counts, indices and edge
masks are unscaled. A pattern is a list of masks, one integer
$\sum_{i\in e}2^i$ for each pair or triple $e$. Loops are implicit.
For example, $[3,5]$ on three positions denotes the path with edges
$01,02$, and $[7]$ denotes the live triple.

\para{Potentials}
The three entries of \file{phases} are ordered by $j=0,1,2$.
Their \file{hazard} fields give $2\lambda,\lambda,0$. Each row
$[m,L,c]$ of \file{potential} contributes $c\,m_{[L]}$ to $B_j$.
The field \file{a} gives the constant from \eqref{eq:phi}.

\para{Linear terms}
In \file{initial} and each phase, a row $[\mathrm{tag},m,L,c]$
of \file{linear} contributes $c$ times the indicated expression
to $A_{\rm in}$ or $A_j$. The roots are averaged out in every row.
\[
\begin{array}{cll}
\toprule
\text{Tag} & \text{Pattern factor} & \text{Multiplier}\\
\midrule
\texttt{eq}    & [L]_1(S;x_0) & 1-a d_{x_0}-D_{x_0}\\
\texttt{Dinit} & [L]_1(S;x_0) & 1/a-d_{x_0}\\
\texttt{D}     & [L]_1(S;x_0) & 1-D_{x_0}\\
\texttt{Q}     & \one\{S[\mathbf x]=L\} & a/2-Q_{x_0x_1}\\
\bottomrule
\end{array}
\]
Only \file{eq} permits negative $c$. The first two tags occur solely
in the initial check. The last row uses one exact labelling.

\para{Squares}
A block $[\mathrm{tag},r,L,\mathcal F,V]$ in \file{squares} specifies
the pattern $L$ of the first $r$ roots, a list $\mathcal F$ of flags
and a matrix $V$. An entry $[l,L']$ of the list gives the flag
$[L']_r$ with $l$ free positions. Each row of $V$ gives the
coefficients of one flag combination. Sum the quadratic expressions
for all rows and average over the roots.
\begin{itemize}\setlength{\itemsep}{2pt}
\item The tag \file{flag} denotes an ordinary square and \file{D}
multiplies it by $1-D_{x_0}$. The suffix of \file{Q3}, \file{Q5}
or \file{Q6} is the mask of the pair for the multiplier
$a/2-Q_{x_i x_j}$.
\item For \file{hess}, the flag list is empty. Each row supplies the
vector $z$ in \eqref{eq:hess} on a labelled four-position pattern.
\item The tags \file{jump1} and \file{color2} specify the two cases of
\eqref{eq:special}, in that order. There are two lists, for $h$ first
and $g$ second. In \file{jump1} the $h$ flags fix $(x,y,z)$ pointwise.
In \file{color2} the $h$ list consists of five-position patterns.
Each event accepts both orders of the last two positions, counting a
match only once. The integral in $y,z$ is taken after forming the
products in \eqref{eq:special}.
\end{itemize}
\noindent
Rows in \file{cross} concatenate $v_0,v_2$ from \eqref{eq:cross}.
There are $11$ initial vectors, four of them for \file{hess}, then
$600$, $572$ and $568$ vectors in the three phases and $102$ shared
pairs in \file{cross}. In both special blocks check that each $h$ event requires
$H_{xyz}=1$. For \file{color2} also check disjointness after
allowing the two orders of $y,z$.

\para{Insertion tests}
Each row $[p,q,L,V]$ of \file{insertion} gives $p,q$ in the
order $b_0,b_1,b_2$, then $f$ as a sum of labelled terms $[m,L',c]$
in $L$ with $c\ge0$ and ordinary square blocks in $V$ with tags
omitted. Integrate all positions except $0,1$. The $21$ rows use
$324$ labelled terms and $24$ square vectors.

\subsection{How to search for a certificate}

One can recover the optimization problem from the verification rules.
Fix $a,\lambda$, the pairs $p_\ell,q_\ell$ and the lists of flags.
The potential coefficients are free variables. For a list of flags
$\mathbf f$ replace a sum of squares by
$\mathbf f^{\mathsf T}X\mathbf f$ with $X\succeq0$. Indeed, rows
$v$ of coefficients give $X=\sum_v v v^{\mathsf T}$, viewing each
$v$ as a column. Conversely, a positive semidefinite matrix has such
a decomposition by orthogonal diagonalization. The same construction
applies to the quadratic forms \eqref{eq:hess} and \eqref{eq:special}
and to the concatenated vectors of \eqref{eq:cross}. This makes all
coefficients in \eqref{eq:expand} linear in the matrix entries and
scalar variables. In particular the test $f_\ell$ can be varied
because its two time polynomials are fixed.

For each connected class of order at least two introduce a variable
$z_{j,L}\ge0$. Set $z_{j,L}=0$ for disconnected classes. Impose $c_j(L)+z_{j,L}\ge0$ and
$\sum_{[L]:\,|L|=m}z_{j,L}\le\eps$ for $0\le j\le2$ and $2\le m\le6$. These conditions
are equivalent to the corresponding inequalities in \eqref{eq:budgets},
by taking $z_{j,L}=\max\{0,-c_j(L)\}$. The remaining constraints are
linear equalities and inequalities together with the positive
semidefinite constraints. Thus one can minimize $\beta$ by semidefinite
programming. Storing rational vectors for the squares makes their
positivity automatic. The residual check measures the actual errors
after rationalization.

\subsection{Verification materials}

The directory \file{Turan35142} contains a Lean~4 formalization of
the whole proof, including the passage from the finite calculation
to the extremal density. In \file{Main.lean} the theorems
\file{Triple.turan\_exact} and \file{Triple.turan\_35142} give the
two density bounds in~\eqref{eq:main}, and \file{Triple.count\_35142}
is the finite statement for $n\ge283808k$ in natural numbers. Build
and audit instructions for Lean and Mathlib~4.24.0 are given in its
\file{README.md}. The coefficient tables, such as
\file{PotentialData.lean}, are included as Lean source, so the build
needs neither Python nor an optimization solver. The large finite
pattern checks use \file{native\_decide}, so this verification relies
on the Lean compiler. The file \file{audit.txt} lists the axioms used
by the main theorems: besides Lean's three standard axioms
\file{propext}, \file{Classical.choice} and \file{Quot.sound}, these are \file{Lean.ofReduceBool} and
\file{Lean.trustCompiler}, and there are no project axioms or
unproved statements.

The Python verifier follows Section~\ref{sec:check} literally and
produces the counts and deficit bounds in Tables~\ref{tab:start}
and~\ref{tab:drift}. Its initial check is \file{initial.py}; for
the drift, \file{trajectory.py} uses
\file{insertion.py} to expand the tests and \file{sign.py} to check
their time weights, then evaluates \eqref{eq:orbitsum} and
checks~\eqref{eq:budgets}.

Two details help compare the two implementations. First, the
formalization adds individual nonnegative corrections on connected
representatives, checks their total at each order, and checks
nonnegativity of the corrected expressions. This is the same use of
Lemma~\ref{lem:connected} as in the proof following
Certificate~\ref{cert:main}, but it does not produce the deficit
column of Table~\ref{tab:drift}. Second, for the time inequalities
it uses a different elementary lower bound. At a rational centre
$c>0$, write
$x=1-u/c$. For all $x<1$,
\[
             -\log(1-x)\ge\frac{6x-x^2}{6-4x}.
\]
Indeed the difference is zero at zero and its derivative is
$4x^3/((1-x)(6-4x)^2)$, so its minimum occurs at zero.
For $0<c\le1$, use the same dyadic reduction and finite sum $L$
as in Section~\ref{sec:check} to bound $-\log c$ from below.
As before, check $p\ge0$ separately. Clearing the positive denominator $6-4x$
leaves a polynomial of degree at most four whose coefficients can be
checked in the interval basis of \eqref{eq:Bern}.

\section{The obstruction from complete \texorpdfstring{$3$}{3}-graphs}\label{sec:limits}

Here we allow $a$ in~\eqref{eq:phi} to vary. For $m\ge2$ let
\[
 t_m=\frac{2}{a+\sqrt{a^2+4(m-1)(m-2)}},\qquad
 T_m=m t_m(1-a t_m/4).
\]
Giving every vertex of $K_m^{(3)}$ weight $t_m$ satisfies
$a t_m+(m-1)(m-2)t_m^2=1$. Thus $\frac32\Phi_F=T_m$ as
in~\eqref{eq:target}. Since $\alpha(F)=2$ we need $\rho\ge T_m/2$.

To see that equal weights suffice, take a maximizer with smallest
positive support on any fixed complete $3$-graph. Holding the sum
of two positive weights $w_i,w_j$ fixed, the only varying term
of $\Phi_F$ is
\[
 \left(a-2\sum_{l\ne i,j}w_l\right)w_iw_j .
\]
The coefficient is strictly positive, since otherwise we could
move to an endpoint without decreasing $\Phi_F$. Hence all positive weights are equal.
If the support has size $m\ge2$, stationarity gives their common
value $t_m$, and $2(m-2)t_m<a$. For $0<a<2$ this implies
\[
 m<2+\frac{3a^2}{4-a^2}
\]
by substituting $a/(2(m-2))$ into the increasing stationary
polynomial when $m>2$. A singleton gives $3\Phi_F/(2\alpha(F))$
at most $3/(4a)=T_2/2$. Thus the strongest necessary lower bound
on $\rho$ from complete $3$-graphs is the maximum of $T_m/2$
over the indicated integers $m\ge2$.

For $a=1.935$ the upper cutoff is $469769/10231$. Comparing
$m=2,\ldots,45$ gives a unique maximum at $m=26$, with
\[
  0.50048877434<T_{26}/2<0.50048877435 .
\]
For example, bracket each square root between consecutive multiples
of $10^{-30}$ by integer square root and use monotonicity of
$t(1-at/4)$ on $[0,1/a]$. The lower endpoint for $m=26$ exceeds
all other upper endpoints.

For the asymptotic calculation put $x=1/m$ and $\sigma=m t_m$ (the total weight).
The equation $(1-3x+2x^2)\sigma^2+ax\sigma=1$ gives, for fixed $a$,
\[
 T_m=\sigma-\tfrac a4 x \sigma^2
 =1+\tfrac34(2-a)x+
   \left(\tfrac38(3-a)^2-1\right)x^2+O(x^3).
\]
This proves the strict obstruction for $a<2$. The expansion is
uniform near $a=2$ by the explicit formula for $t_m$.

At $a=2$, substituting $\sigma=3/2$ in the stationary equation gives
a left side greater than one for $0\le x\le1/2$, so $0<\sigma<3/2$.
Completing the square in $x$ gives
\[
 T_m=\tfrac32 \sigma-\tfrac12\sigma^3+\tfrac32 \sigma^2(\sigma-1)x-\sigma^3x^2
 \le 1+\frac{(\sigma-1)^2(\sigma-16)}{16}\le1 .
\]
Equality throughout would require $\sigma=1$ and $x=0$. Consequently
every maximizing $m$ tends to infinity as $\eta=2-a\downarrow0$.
At a maximum $T_m>1$, so
\[
 T_m=1+\tfrac34\eta x-\tfrac58 x^2+O(\eta x^2+x^3)
\]
forces $x=O(\eta)$. The quadratic is maximized at $x=3\eta/5$.
Taking $m$ nearest to $5/(3\eta)$ gives the matching lower bound,
so $\max_{m\ge2}T_m/2=\tfrac12+\tfrac9{80}\eta^2+O(\eta^3)$.

\end{document}